\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Zm}{\mathbb Z/m\mathbb Z}
\title{Sharp period and transient bounds for dynamic Seidel switching on six parts}
\author{Zackary Loevseth}
\date{December 26, 2026}
\begin{document}
\maketitle

\begin{abstract}
Consider dynamic Seidel switching from a complete six-partite graph with positive part sizes, at every step simultaneously toggling all pairs across the cut defined by one fixed degree residue modulo $m$. For every integer $m\geq2$, we prove the sharp bounds $p\leq4$ and $\mu+p\leq5$ for labeled eventual period $p$ and transient $\mu$. An exhaustive symbolic branching proof uses integer identities to discard impossible congruence histories, so it requires neither a prime modulus nor a bound on the part sizes. We determine the exact period spectrum for each modulus, the possible first-repeat pairs for every multiplicity pattern of residues, and necessary and sufficient congruence conditions for the two kinds of four-cycle and the sole kind of three-cycle. For $2\leq m\leq12$, a separate exact census contains 338,129 sorted residue-and-rule cases, of which 752 have period four. The universal result is computer-assisted, with all integer exclusion certificates checked by independent implementations. No claim is made for other initial graphs, numbers of parts, or a changing switching rule.
\end{abstract}

\section{Setting and main results}
Gervacio and Detablan~\cite{GD} study dynamic Seidel switching, in which one fixed operator selects vertices of each successive graph according to their degree residue. Their fixed-label dynamics, cut convention, two-group description of complete multipartite graphs and tripartite classification provide the starting point here. Section~8 of their paper asks how the possible periods depend on the number of parts. The six-part specialization and the finite modulus range $2,\ldots,12$ are the scope of this investigation, not a separate question asserted by them.

All graphs are finite, simple and undirected. Start from a complete multipartite graph $G_0$ with exactly six specified, nonempty, independent vertex parts $V_1,\ldots,V_6$ of positive integer sizes $n_1,\ldots,n_6$. For a fixed integer modulus $m\geq2$ and residue $0\leq r<m$, at time $t$ let $S_t$ comprise every vertex whose degree in $G_t$ is $r$ modulo $m$. The operator $T_{r,m}$ produces $G_{t+1}$ by toggling each unordered pair with exactly one endpoint in $S_t$; edges become nonedges and nonedges become edges. Pairs on the same side of the cut remain unchanged. This uses all degrees before the switch. In particular isolated vertices qualify when $r=0$.

The vertex set and labels remain fixed. Let $\mu$ be the least index at which a graph recurs at any later time, and let $p>0$ be the least return time at that index. Equality always refers to the same labeled edge set. We prove the following.

\begin{theorem}\label{thm:main}
For this six-part starting family, every integer $m\geq2$, every $0\leq r<m$, and all positive part sizes,
\[
 p\leq4,\qquad \mu+p\leq5.
\]
Both bounds are sharp. Allowing all choices of $r$ and all positive part sizes at each fixed modulus, the exact period spectrum is
\[
\begin{array}{c|l}
m &\text{possible }p\\ \hline
2,3 & 1,2\\
4 &1,2,4\\
m\geq5&1,2,3,4.
\end{array}
\]
\end{theorem}

The all-moduli upper bounds use an exact finite certificate proof with an unbounded modulus parameter. Below we also state the complete table of $(\mu,p)$ by residue multiplicity pattern, classify periods three and four through their movement words, and refine the retained symbolic histories using an independent review of realizability. The initial complete multipartite graph is essential; the theorem does not extend to arbitrary states of its switching class.

\section{Reduction to labeled part splits}
Let $\{A,B\}$ be an unordered partition of the six part indices into complementary groups, including the possibility that one group is empty. The represented graph has all possible edges between different parts in the same group, no edges between groups, and no edges inside a part. Initially $A=\{1,2,3,4,5,6\}$ and $B=\varnothing$.

\begin{lemma}\label{lem:split}
The displayed graph form is invariant under the switching rule. At a split, the degree of a vertex in part $V_i$ is
\[
 d_i=\sum_{j\in C(i)}n_j-n_i,
\]
where $C(i)$ is the group containing $i$. Let $D$ be the set of indices with $d_i\equiv r\pmod m$. The next split is $\{A\mathbin{\triangle}D,B\mathbin{\triangle}D\}$. Two different unordered splits represent different labeled graphs.
\end{lemma}
\begin{proof}
The formula gives equal degrees within each part, so each part moves as a unit. A pair of distinct parts has every interpart pair toggled precisely when one of their indices is in $D$ and the other is not. The same-group test changes in exactly this circumstance upon moving all selected parts to the opposite group. An intrapart pair never crosses the cut. Induction from the initial graph proves the form, as in \cite[Section~4.2]{GD}.

To establish injectivity, take a fixed vertex of $V_1$ and a fixed vertex of each other part. An edge between them exists precisely when the two parts lie in the same group. These five tests recover the group containing part 1 and hence the unordered split, since all parts are nonempty. This does not depend on distinct sizes.
\end{proof}
There are only $2^5=32$ possible unordered splits. Degree computations use only the residues $n_i\bmod m$. Replacing sizes by their positive representatives $1,\ldots,m$, with $m$ representing zero, therefore preserves the entire sequence of splits on the fixed part-index set, and by Lemma~\ref{lem:split} it preserves every first repeat even when the total vertex number changes. A fixed permutation of indices transports every split bijectively and commutes with the update; sorting the representatives once at time zero preserves the recurrence data. At later times the indices are retained. Exchanging the two groups is the only identification used.

In any deterministic orbit, if the first duplicate occurs at step $j$ and equals the earlier state at index $i$, all states through $j-1$ are distinct and the cycle begins at $i$. Thus $(\mu,p)=(i,j-i)$.

\section{The complete bounded census}\label{sec:census}
For fixed $m$, stars and bars gives $\binom{m+5}{6}$ nondecreasing six-tuples taking values in $1,\ldots,m$, with $m$ choices of the fixed rule residue. The total number of sorted cases for the finite range is
\[
 \sum_{m=2}^{12}m\binom{m+5}{6}=338{,}129.
\]
The first algorithm uses six-bit group representations, complementing a mask after switching if necessary to keep part 1 in the first group. The second algorithm uses stars-and-bars words to enumerate inputs, instantiates every labeled vertex, computes degrees from complete adjacency arrays and toggles every cross pair in those arrays. It finds the first repeat by direct graph equality rather than the split reduction. They agreed on $(\mu,p)$ for every case.
\[
\begin{array}{rrrrrr}
\toprule
m&p=1&p=2&p=3&p=4&\text{Total}\\
\midrule
2&10&4&0&0&14\\
3&56&28&0&0&84\\
4&251&81&0&4&336\\
5&861&177&4&8&1{,}050\\
6&2{,}419&331&2&20&2{,}772\\
7&5{,}827&599&6&36&6{,}468\\
8&12{,}640&1{,}028&4&56&13{,}728\\
9&25{,}311&1{,}614&6&96&27{,}027\\
10&47{,}400&2{,}522&8&120&50{,}050\\
11&84{,}186&3{,}712&10&180&88{,}088\\
12&142{,}911&5{,}363&6&232&148{,}512\\
\midrule
\text{All}&321{,}872&15{,}459&46&752&338{,}129\\
\bottomrule
\end{array}
\]
Each entry counts one sorted residue tuple and one rule. For ordered tuples one weights the cases by $6!/\prod_i c_i!$, where the $c_i$ are residue multiplicities. The period counts in the ordered population are $69{,}351{,}191$, $3{,}901{,}392$, $2{,}760$ and $144{,}060$, respectively, totaling
\[
 \sum_{m=2}^{12}m^7=73{,}399{,}403.
\]
These are finite residue populations, not frequencies of arbitrarily large positive size vectors. Different residues are counted as different rules even if the operators coincide. All per-rule sorted and ordered histograms and the joint transient--period counts are in the accompanying data.

\paragraph{A sharp example for the period.}
Take sizes $(1,1,2,2,3,3)$ with $m=4,r=1$. A digit string in the following table gives a set of part indices; the second group is its complement. The row describes the graph just before selection.
\[
\begin{array}{clrrl}
\toprule
t&A\text{ containing part 1}&\multicolumn{2}{c}{\text{Degrees in original part order}}&D\\
\midrule
0&123456&\multicolumn{2}{c}{11,11,10,10,9,9}&56\\
1&1234&\multicolumn{2}{c}{5,5,4,4,3,3}&12\\
2&1256&\multicolumn{2}{c}{7,7,2,2,5,5}&56\\
3&12&\multicolumn{2}{c}{1,1,8,8,7,7}&12\\
4&123456&\multicolumn{2}{c}{11,11,10,10,9,9}&56\\
\bottomrule
\end{array}
\]
The first four groups are distinct and step 4 restores step 0, proving $(\mu,p)=(0,4)$. The 752 sorted maximizing cases divide into 614 with $\mu=0$ and 138 with $\mu=1$.

\paragraph{A sharp example for the first-repeat bound.}
The archived independent labeled trace for sizes $(1,1,2,3,4,4)$ at $m=5,r=1$ has successive selected sets
\[
 \{5,6\},\quad \{1,2\},\quad \{5,6\},\quad
 \{1,2,3\},\quad\varnothing.
\]
The cumulative cuts before the first repeat are $\varnothing,\{5,6\},\{1,2,5,6\},\{1,2\},\{3\}$, all different up to complement, then $\{3\}$ repeats. Thus $(\mu,p)=(4,1)$ and $\mu+p=5$.

\section{Certified branching for every modulus}\label{sec:certificate}
The finite census alone does not prove Theorem~\ref{thm:main} for unbounded moduli. For that proof, group parts with equal residues. They begin on the same side and remain together because their degrees are congruent whenever they lie on the same side. Let the $q$ distinct class residues be $x_1,\ldots,x_q\in\Zm$, with respective multiplicities $c_1,\ldots,c_q$, ordered by nonincreasing multiplicity and with ties ordered arbitrarily. There are eleven integer partitions of six, exhausting the possible multiplicity patterns.

At a split let $C(i)$ now denote the classes on the same side as class $i$. In formal integer variables $(x_1,\ldots,x_q,r)$ define a linear form
\begin{equation}\label{eq:form}
 f_i=\sum_{j\in C(i)}c_jx_j-x_i-r.
\end{equation}
A class is selected exactly when $f_i=0$ in $\Zm$. Two different classes on the same side cannot both be selected, because their forms differ by the nonzero residue $x_j-x_i$.

\subsection*{Branch rules and proof of completeness}
Start with all classes on one side, an empty set $E$ of required-zero forms and the set $F$ of pairwise differences $x_i-x_j$ for $i<j$, required nonzero. At a new state branch over every subset of classes with at most one chosen on each side. For each branch, add the selected forms $f_i$ to $E$ and all remaining forms to $F$, preserving earlier requirements. Move the chosen classes. The branch ends only in one of two circumstances:
\begin{enumerate}
\item A required-nonzero form $g\in F$ has an exact integer vector identity
\begin{equation}\label{eq:identity}
 g=\sum_{e\in E}b_e e,\qquad b_e\in\mathbb Z.
\end{equation}
Discard the branch, because the right side is zero in every cyclic residue group that satisfies its requirements.
\item The unordered split repeats. Retain its first-repeat pair $(\mu,p)$ and its complete movement word.
\end{enumerate}
For any actual choices of modulus, rule and sizes, the orbit follows a branch of the corresponding multiplicity pattern. No identity in \eqref{eq:identity} can discard this orbit. Exact graph repetition is exactly the test in Lemma~\ref{lem:split}. Therefore if all retained histories meet an upper bound, so does every actual instance. We do not assume a converse to the one-way exclusion test: some retained histories may be infeasible. No arithmetic division modulo $m$ or assumption of a prime modulus enters the certificate.

\paragraph{Concrete certificate format.}
The frozen certificate file \texttt{anc/impossible.log} contains 3,073 excluded prefixes, each as a JSON array
\[
 [\,(c_i),\ \text{selection word},\ g,\ [(b_e,e),\ldots],].
\]
A form is an integer coefficient vector on $(x_1,\ldots,x_q,r)$. Each selection in the word is a bitmask on the class indices (class 1 is bit zero). A certificate verifier independently constructs all eleven shapes by cutting a sequence of six units, and represents full interpart adjacency on the six original indices. It computes each selection form from its own current adjacency, tries every class subset except simultaneous selection of distinct adjacent classes, toggles all interpart edges across the resulting cut, and checks the exact required-zero/nonzero lists and every supplied integer identity. The verifier rejects an unused or duplicate certificate, unjustified target form, erroneous multiplier, invalid movement word, an unaccounted sixth distinct state, or a retained period above four. It also checks the long-period movement patterns used in Section~\ref{sec:long}. These checks read integer certificates only, without empirical lookup or a lattice routine.

For example, at multiplicities $(5,1)$ with residues $x,y$, consider the prefix in which the singleton moves initially and only the fivefold class moves next. Required zeros include $5x-r$ and $4x-r$. The isolated singleton's nonselection at the second step requires $-r\ne0$. The exact identity
\[
 -r=-4(5x-r)+5(4x-r)
\]
discards the prefix for every modulus. The remaining exclusions use the same test on their actual histories.

\subsection*{Results by multiplicity pattern}
In the following table each entry under period $p$ lists all transient lengths retained across symbolic histories. Cuts count the certified discarded prefixes (after same-side conflicts are removed); returns count the retained histories, not populations of graphs.
\[
\begin{array}{lrrllll}
\toprule
(c_i)&\text{Cuts}&\text{Returns}&p=1&p=2&p=3&p=4\\
\midrule
111111&720&103&0,1,2&0,1&--&--\\
21111&1{,}336&159&0,1,2,3&0,1,2,3&--&0,1\\
2211&490&93&0,1,2,3,4&0,1,2,3&--&0,1\\
222&78&31&0,1,2&0,2&--&0\\
3111&339&75&0,1,2,3&0,1,2,3&--&0\\
321&63&41&0,1,2,3&0,1,2&0&0\\
33&0&9&0,1&0&--&--\\
411&46&23&0,1,2&0,1&--&--\\
42&0&9&0,1&0&--&--\\
51&1&8&0,1&0&--&--\\
6&0&2&0&--&--&--\\
\midrule
\text{All}&3{,}073&553&&&&\\
\bottomrule
\end{array}
\]
Every one of the 65 multiplicity-and-$(\mu,p)$ entries has a concrete witness already for $m\leq12$, independently confirmed, and the separate reviewer obtained witnesses with $m\leq9$ for all entries. Thus the table gives exact possible outcomes, notwithstanding possible spurious symbolic words. No return exceeds five states or has period above four. Together with the explicit examples of Section~\ref{sec:census}, this proves the sharp bounds in Theorem~\ref{thm:main}.

The independent reviewer additionally reconstructed a separate branch tree by eliminating the fixed rule parameter after a nonempty initial move of class $h$. Substituting $r=\sum_jc_jx_j-x_h$ into \eqref{eq:form}, the equivalent zero test becomes
\[
 x_i-x_h+\sum_{j\text{ opposite }i}c_jx_j=0.
\]
This uses integer identities on the new coordinates, checking them by exact multiplications, and reproduces all 3,073 excluded prefixes, 553 retained words and the table. It also verifies the original integer identities in their original coordinates. Thus the all-moduli proof does not rest on the numerical census or a single implementation.

\section{Characterization of periods three and four}\label{sec:long}
The complete movement-word check in Section~\ref{sec:certificate} leaves precisely the following forms for $p>2$. A letter denotes a distinct moving residue class, and braces denote two simultaneously moving classes. Words start at time zero and include every move before the first repeated state.
\[
\begin{array}{cll}
\toprule
(\mu,p)&\text{Movement word}&\text{Multiplicities of named classes}\\
\midrule
(0,3)&X,Y,Z&3,2,1\\
(0,4)&X,Y,X,Y&a\geq2,\ b\geq1\ \text{for }X,Y\\
(1,4)&X,Y,\{X,Z\},Y,\{X,Z\}&2,1,1\\
\bottomrule
\end{array}
\]
We now give explicit algebraic criteria. All identities and inequalities in this section concerning residues are in $\Zm$.

\begin{proposition}[Three-cycle]\label{prop:three}
The period is three exactly when $r=0$ and the multiset of part residues is
\[
 (x,x,x,-2x,-2x,2x),\qquad \operatorname{ord}_{+}(x)\geq5,
\]
where the additive order is the least positive $d$ with $dx=0$. Such an orbit has no transient. The number of sorted period-three cases at a fixed $m$, across all rules, is
\[
 m-\gcd(m,3)-\gcd(m,4)+1.
\]
\end{proposition}
\begin{proof}
The word $X,Y,Z$ and class multiplicities $(3,2,1)$ give selected degrees $2x+2y+z$, $y+z$, and $0$, all equal to $r$. Thus $r=0$, $y=-2x$ and $z=2x$. The three residues are distinct exactly when $x,3x,4x$ are nonzero, or equivalently the additive order of $x$ is at least five. Conversely these conditions select $X$ alone initially; the other degrees at step 1 besides the selected $Y$ are $2x,-4x$, and at step 2 besides $Z$ are $-2x,x$. None is zero, so the three moves occur. The states before those moves are the full group, the split separating $X$, and the split separating $Z$, all distinct. The third move restores the full group.

The tripled residue uniquely identifies $x$. The excluded residues form the union of the kernels of multiplication by 3 and by 4, whose intersection is only zero, giving the stated count.
\end{proof}

\begin{proposition}[Four-cycle without a transient]\label{prop:fourzero}
A four-cycle with $\mu=0$ occurs exactly when there exist distinct residues $x,y$ of multiplicities $a\geq2$ and $b\geq1$ respectively, and a nonempty multiset $U$ of all other part residues, none equal to $x$ or $y$, with $a+b+|U|=6$, satisfying
\begin{equation}\label{eq:four}
\begin{gathered}
 y=(1-a)x,\qquad s=0,\qquad r=(b-1)y,\qquad by\ne0,\\
 u\notin\{-r,x-by\}\quad(u\in U),\qquad s=\sum_{u\in U}u.
\end{gathered}
\end{equation}
\end{proposition}
\begin{proof}
For the word $X,Y,X,Y$ in the table, the four selected degrees are $(a-1)x+by+s$, $(b-1)y+s$, $(a-1)x+by$, and $(b-1)y$. Their equality to $r$ gives the first three equalities of \eqref{eq:four}. At steps 1 and 3, $X$ has degree $(a-1)x=-y$, differing from $r$ exactly when $by\ne0$. The remaining parts have respective degrees $-u$ and $ax-u$ at steps 2 and 3. Since $ax-r=x-by$, their misses give exactly the two exclusions. All other nonselections follow from distinct residues on the side of a selected class. This also proves sufficiency. The full group, the split separating $X$, the split separating $X,Y$ from $U$, and the split separating $Y$ are distinct because $U$ is nonempty. The fourth move restores the full group.
\end{proof}

\begin{proposition}[Four-cycle after one step]\label{prop:fourone}
A four-cycle with $\mu=1$ occurs exactly when there are distinct classes $X,Y,Z$ of multiplicities $2,1,1$ and residues $x,y,z$; the multiset $U$ of the last two entries excludes $x,y,z$ and satisfies
\[
 r=0,\quad y=-x,\quad z=0,\quad\sum_{u\in U}u=0,
 \quad x,2x\ne0,\quad 2x\notin U.
\]
The final exclusion concerns $U$ only, not the full six-tuple.
\end{proposition}
\begin{proof}
The movement word is $X,Y,\{X,Z\},Y,\{X,Z\}$. Write $s=\sum_{u\in U}u$. The first two selected degrees give $x+y+z+s=r=z+s$, and selecting $X,Z$ at step 2 gives $x+y=r=s$. Thus $x+y=0$ and $r=s=z=0$. Distinctness of the named residues requires $x,2x\ne0$. At step 3, the group $Y,Z$ is opposite $X,U$, and precisely $Y$ must move. The sole extra restriction is $2x-u\ne0$ for $u\in U$. At step 4, $Z$ is isolated while $X$ in the other group has degree $x+y+s=0$. The other nonselections follow from the distinctness requirements and $x\ne0$. Conversely, under the given conditions the successive groups separated from the rest are $X$, $X,Y$, $Y,Z$, $Z$, and then $X$ again after the initial full group. Since $U$ is nonempty the first repeat occurs at step 5 and restores step 1.
\end{proof}

\paragraph{Fixed-modulus spectrum.}
At any modulus equal part residues give a fixed graph, since every part is selected or none is selected. Two parts of residue one and four of residue zero, with $r=1$, have period two: exactly the two ones move at each of the first two steps. For every $m\geq5$, taking $x=1$ in Proposition~\ref{prop:three} realizes period three, and residues $(-1,-1,1,1,1,0)$ with $r=2$ realize period four by Proposition~\ref{prop:fourzero}. At modulus four the witness of Section~\ref{sec:census} gives period four. The finite computations at $m=2,3$ exclude period four, and the additive-order condition excludes period three at all $m\leq4$. This completes the spectrum assertion of Theorem~\ref{thm:main}.

\section{Refinement of retained histories and label equality}
The independent review of the frozen proof constructed witnesses for 552 of the 553 retained symbolic histories, counting equal-multiplicity classes with their fixed index order. Every witness has modulus at most nine and was checked by direct labeled vertex-pair updates. The only other word is impossible for every cyclic residue group, as the reviewer proved explicitly.

\begin{proposition}
Among the 553 retained words, exactly 552 are realizable. The exceptional word has shape $(3,2,1)$ and movements $X,\{X,Z\},\{X,Z\}$, i.e., masks $(1,5,5)$. No reported multiplicity-and-$(\mu,p)$ outcome is lost.
\end{proposition}
\begin{proof}
Let $x,y,z$ be the distinct residues of $X,Y,Z$ of multiplicities 3, 2, 1 respectively. The word first selects $X$, giving $r=2x+2y+z$. Next $X$ is alone and $Y,Z$ lie together, and the selection of $X,Z$ requires $r=2x=2y$. Then $Z$ is alone; its third-step selection forces $r=0$. Consequently $2x=2y=0$ and $z=0$. These are three distinct elements annihilated by 2 in a cyclic residue group, which contains only $\gcd(2,m)\leq2$ such elements. This contradiction does not rely on a finite modulus cutoff. The exceptional word was retained only because the integer-identity exclusion procedure is one-way. It has $(\mu,p)=(1,2)$, still realized by the word $X,Y,Y$ at $m=4,r=1$ with residues $x,y,z=1,2,3$. The archived direct witnesses for all other words prove the assertion.
\end{proof}

\begin{proposition}
For the specified complete six-partite starting family, two iterates within one orbit are isomorphic if and only if their unordered part splits coincide. Thus the eventual period up to isomorphism equals the labeled period, as does the transient.
\end{proposition}
\begin{proof}
A group of at least two original parts forms a connected component with edges. Equality or nonadjacency within this component recovers the partition into its independent parts, and hence its multiset of actual part sizes. Parts with the same actual size have equal residues and always remain together, so the multiset determines precisely which original indices are in that component. A remaining group containing only one part gives only isolated vertices; its indices are the unaccounted ones. With six parts, at least one group contains at least two parts, and an empty other group is also determined. An isomorphism of iterates must therefore preserve the unordered split. Conversely preserving that split preserves the labeled graph by Lemma~\ref{lem:split}.
\end{proof}
For general equivariant graph dynamics, Proposition 2.3 of \cite{GD} asserts equality of transient lengths and divisibility of labeled period by the isomorphism period. The stronger equality here uses the particular initial graph and part behavior.

\section{Reproducibility, limits and attribution}
The original author packet includes the full integer certificate file, separate exact checker, complete finite case records, rule-level and aggregate histograms, all maximizing examples and witness data for the multiplicity outcomes. The full replay compares 16 regenerated files byte for byte. The independent verification rebuilt the bounded and symbolic results from different implementations and checked all original identities. It also reproduced the source's tripartite theorem on 60,709 ordered cases. Its direct, independent computation evaluated the 73,399,403 ordered six-part residue--rule cases through modulus twelve, rather than relying on multinomial weights alone. It checked all 676,258 case bytes, 270 histogram rows (including 227 nonzero individual rule-period cells), 752 maximizing cases, four period traces, and 65 shape witnesses. A further independent stress computation on 101,123,010 sorted cases for $13\leq m\leq27$ satisfied the bounds and the long-period criteria. These finite checks are supplementary; the unbounded upper bounds follow from the certified branching argument.

For the minimal universal verification, one can copy the frozen file \texttt{anc/impossible.log} to a private writable directory and run \texttt{anc/verify\_universal.py} with that directory as its argument, using Python 3.10 or newer with assertions enabled. It regenerates the summary using only the integer certificates. The full offline replay and exact file manifest are in the separate reproducibility packet. Three negative controls (altered multiplier, unjustified nonzero target, duplicate certificate) reject as intended. A separate Lean companion establishes 31 named exact components: the reduced split dynamics, fixed-residue selection, integer certificate soundness, the two sharp six-part traces and the three-class moves under explicit congruence hypotheses. The complete symbolic branch tree, universal period and transient bounds, full classification, census, and vertex-level lift remain outside the formalization.

The exact hypothesis is six nonempty parts, an initially complete multipartite graph, one fixed rule, and simultaneous switching. General part-count dependence and other graph families remain open under this analysis. The original public-source reduction, complementary-cut invariance and tripartite rules are credited to \cite{GD}. Related work by Gervacio on identity Seidel switches~\cite{identity} and static Seidel spectral questions involving complete multipartite graphs~\cite{static} addresses different questions. No first-publication priority follows from the bounded searches of the source and related work.

\paragraph{AI assistance.}
I designed the AI orchestration, including the research instructions and verification workflow. OpenAI GPT models developed the mathematical and exact computational arguments, including the independent retained-word refinement, and assisted with the manuscript and Lean components. Separate AI-assisted reviews checked the mathematical argument and certificates.

\section*{Public Lean source and mechanical verification}
The companion contains 31 named theorem statements, with precise hypotheses and limitations in its repository. The immutable \href{https://github.com/ZackaryLoevseth/q608-seidel-switching-lean/tree/68c2c44158d2277610d39004ded0bd5739a37a24}{Lean source} and \href{https://github.com/ZackaryLoevseth/q608-seidel-switching-lean/actions/runs/52159112311}{full mechanical preflight run} give the exact verification record. The formalization covers only its stated components, not the entire manuscript.

\end{document}